\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={The deformed Fredkin chain is gapped for every area weight below one},pdfauthor={Yan Ru Pei},pdfkeywords={Fredkin spin chain, Dyck paths, spectral gap, frustration-free Hamiltonians, finite-size criterion, Perron-Frobenius}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\up}{\mathsf u}
\newcommand{\dn}{\mathsf d}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\rev}[1]{\overleftarrow{#1}}
\newcommand{\hatket}[1]{|\widehat{#1}\rangle}
\newcommand{\Hopen}{H_{\mathrm{open}}}
\newcommand{\Pib}{\Pi_{\mathrm{bal}}}
\newcommand{\Pio}{\Pi_{\mathrm{open}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The deformed Fredkin chain is gapped\\for every area weight below one}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Zhang and Klich studied an area-weighted deformation of the \(s\)-colour Fredkin spin chain: a frustration-free chain of \(2n\) sites with three-site interactions whose unique ground state is a superposition of \(s\)-coloured Dyck paths with amplitude \(t^{\mathrm{area}/2}\). For \(t>1\) the gap is known to close at least exponentially fast in the length, and at \(t=1\) it closes polynomially. We prove that for every \(s\ge1\) and every \(0<t<1\) the gap of the deformed Fredkin Hamiltonian above its unique ground state is bounded below by a constant \(c(s,t)>0\) that does not depend on \(n\). The proof follows the route that Wang and Lemm recently used for coloured Motzkin chains, which extends the spin-one argument of Andrei, Lemm and Movassagh: a finite-size criterion, approximations of the local ground states at low and high imbalance, and a relative rank-one estimate for normalization factors. Two ingredients are new. The transfer matrix that generates the Dyck normalization factors has zero diagonal, so it is bipartite and has the eigenvalue \(-\lambda\) next to its Perron eigenvalue \(\lambda\); we prove a parity-resolved rank-one estimate, in which the Doob-transform coefficients obey an exact scaling relation that makes the barrier argument independent of the chain length and of \(s\). Dyck paths have no flat steps, so we replace the lowering maps of the Motzkin argument by three new maps: a cyclic shift whose target is a union of two classes, a flip of two crossing pairs at once, and a flip of the second unbalanced up-step together with the last down-step of a block. The three-site interaction enters only through a grouping of sites in pairs. Parts of the argument are taken from the preprint of Wang and Lemm, which has not yet been refereed.
\end{abstract}

\section{Introduction}

\subsection{The model}
Fix an integer \(s\ge1\) (the number of colours) and \(t>0\), and write \([s]=\{1,\dots,s\}\). Each of the \(2n\) sites carries \(\C^{2s}\) with orthonormal basis \(\ket{\up^c},\ket{\dn^c}\), \(c\in[s]\), an up-step and a down-step of colour \(c\) (Zhang and Klich write \(\uparrow^c\) and \(\downarrow^c\)). The deformed Fredkin Hamiltonian of Zhang and Klich \cite[eqs.~(2.1)--(2.7), p.~4]{zk}, with \(t_A=t_B=t\), is
\begin{equation}\label{eq:H}
H=H_F+H_X+H_\partial
\end{equation}
on \((\C^{2s})^{\otimes 2n}\), where
\begin{align*}
H_F&=\sum_{j=2}^{2n-1}\ \sum_{c_1,c_2,c_3=1}^{s}\Bigl(\ket{\phi^{A}_{c_1c_2c_3}}\bra{\phi^{A}_{c_1c_2c_3}}+\ket{\phi^{B}_{c_1c_2c_3}}\bra{\phi^{B}_{c_1c_2c_3}}\Bigr)_{j-1,j,j+1},\\
\ket{\phi^{A}_{c_1c_2c_3}}&=\tfrac{1}{\sqrt{1+t^2}}\bigl(\ket{\up^{c_1}\up^{c_2}\dn^{c_3}}-t\ket{\up^{c_2}\dn^{c_3}\up^{c_1}}\bigr),\qquad
\ket{\phi^{B}_{c_1c_2c_3}}=\tfrac{1}{\sqrt{1+t^2}}\bigl(\ket{\up^{c_1}\dn^{c_2}\dn^{c_3}}-t\ket{\dn^{c_3}\up^{c_1}\dn^{c_2}}\bigr),\\
H_X&=\sum_{j=1}^{2n-1}\Bigl[\sum_{c_1\ne c_2}\ket{\up^{c_1}\dn^{c_2}}\bra{\up^{c_1}\dn^{c_2}}+\tfrac12\sum_{c_1,c_2=1}^{s}\bigl(\ket{\up^{c_1}\dn^{c_1}}-\ket{\up^{c_2}\dn^{c_2}}\bigr)\bigl(\bra{\up^{c_1}\dn^{c_1}}-\bra{\up^{c_2}\dn^{c_2}}\bigr)\Bigr]_{j,j+1},\\
H_\partial&=\sum_{c=1}^{s}\Bigl(\ket{\dn^c}\bra{\dn^c}_1+\ket{\up^c}\bra{\up^c}_{2n}\Bigr).
\end{align*}
Subscripts list the sites on which an operator acts. Two index conventions are fixed by reading: \cite[eq.~(2.2)]{zk} sums over \(j=2,\dots,2n-1\) with three-site terms written on sites \(j,j+1,j+2\), which overruns the chain at \(j=2n-1\); we read the term with index \(j\) as acting on the sites \(j-1,j,j+1\), so that every triple of consecutive sites carries one term. The mismatch sum in \cite[eq.~(2.3)]{zk} is read over \(c_1\ne c_2\). We write \(\Hopen:=H_F+H_X\) for the open chain.

A word \(w=w_1\cdots w_{2n}\) of steps defines a lattice path. Zhang and Klich show that \(H\) is frustration free with ground state \cite[eq.~(2.10), p.~6]{zk}
\begin{equation}\label{eq:GS}
\ket{GS}=\frac{1}{\sqrt{\cN_0}}\sum_{w}t^{A(w)/2}\ket{w},
\end{equation}
where the sum runs over the \(s\)-coloured Dyck walks of length \(2n\) (paths from height \(0\) to height \(0\) that never go below \(0\), in which each up-step and the down-step matched to it carry the same colour), \(A(w)\) is the area under the path and \(\cN_0\) normalizes. The choice \(t_A=t_B=t\) is the one-parameter deformation studied by Salberger, Udagawa, Zhang, Katsura, Klich and Korepin \cite{suz} and by Udagawa and Katsura \cite{uk} \cite[p.~5]{zk}; at \(t=1\) the chain is a form of the coloured Fredkin chain of Salberger and Korepin \cite{sk}.

\subsection{Main result}

\begin{theorem}\label{thm:main}
For every integer \(s\ge1\) and every \(t\in(0,1)\) there is a constant \(c(s,t)>0\) such that, for every \(n\ge2\),
\[
H\ \ge\ c(s,t)\,\bigl(I-\ket{GS}\bra{GS}\bigr)\qquad\text{on }(\C^{2s})^{\otimes 2n}.
\]
In particular \(\ket{GS}\) is the unique ground state of \(H\), and the spectral gap of \(H\) above it is at least \(c(s,t)\), uniformly in the length \(2n\) of the chain.
\end{theorem}

The constant \(c(s,t)\) is not explicit: it comes from a finite-size criterion applied at a block length \(k_0(s,t)\) whose existence is proved by compactness.

\subsection{Context}
The Fredkin chain \cite{sk} is the half-integer-spin sibling of the Motzkin chain; its ground state is a superposition of Dyck paths, and the interaction is three-local. Its area-weighted deformation \cite{suz,zk} has a phase transition at \(t=1\) in the scaling of the entanglement entropy, in analogy with the deformed Motzkin chain of Zhang, Ahmadain and Klich \cite{zak}. The gap is known on two sides of the transition. At \(t=1\) Movassagh proved that the gap of the Fredkin chain vanishes polynomially in the length \cite{mov}. For \(t>1\) the gap is at most exponentially small: Zhang and Klich gave variational upper bounds for \(s>1\) and for \(s=1\) \cite[Theorems~3 and~4, pp.~15 and~17]{zk}, and Udagawa and Katsura proved exponential decay of the finite-size gap by a variational argument \cite{uk}. For \(t<1\) Zhang and Klich proved that the half-chain entanglement entropy is bounded uniformly in the length \cite[Theorem~2, p.~13]{zk}; at the end of their paper they recall numerical evidence that the spectrum is gapped for \(0<t<1\) and every \(s\), and remark that it would be interesting to establish this rigorously \cite[p.~19]{zk}. Theorem~\ref{thm:main} does so for the deformed Fredkin chain.

On the Motzkin side, Andrei, Lemm and Movassagh proved that the spin-one Motzkin chain is gapped for every \(t<1\) \cite{alm}, confirming the corresponding conjecture of \cite{zak} for one colour, and they list the extension to Fredkin chains among the open problems, writing that the developments there are essentially parallel \cite[\S1.7, p.~7]{alm}. Wang and Lemm extended the Motzkin result to every number of colours \cite{wl}. Their key new step replaces the inductions of \cite[Appendix~A]{alm} for the convergence of ratios of normalization factors by a quantitative Perron--Frobenius argument for a transfer matrix \cite[\S8]{wl}. The paper \cite{wl} is a preprint posted on 30 November 2026 (version~1); it has not been refereed. Our proof uses it as described in \S\ref{sec:intro-strategy} and Section~\ref{sec:assembly}, so Theorem~\ref{thm:main} rests on the parts of \cite{wl} listed there. We read each of those parts for its use in the present setting; the remaining, Motzkin-specific parts of \cite{wl} are not used.

\subsection{Strategy, and what is new}\label{sec:intro-strategy}
The architecture is that of Wang and Lemm \cite{wl}, which itself follows \cite{alm}. A projection-lemma argument reduces the full gap to a uniform gap of the open chain, given a boundary penalty on the unbalanced open-chain ground states. The open-chain gap follows from the finite-size criterion of \cite[Theorem~4.3]{alm}, built on the Fannes--Nachtergaele--Werner lemma \cite{fnw}, once a certain overlap of ground-space projectors on \([1,3k]\) is below \(1/2\) for one \(k\). That overlap is controlled sector by sector by approximating the local ground states, separately at low and at high imbalance, by states supported on low-area walks, and by a relative rank-one estimate for the normalization factors of a middle block. The Fredkin chain differs from the Motzkin chain in three respects, and each difference is handled as follows.
\begin{enumerate}
\item \emph{The interaction is three-local.} Grouping the sites in pairs turns \(\Hopen\) into a nearest-neighbour, translation-invariant, frustration-free chain whose local ground spaces are those of \(\Hopen\) (Lemma~\ref{lem:blocking}). The finite-size criterion then applies at even block lengths in sites, and all other arguments are carried out on sites.
\item \emph{The transfer matrix is bipartite.} The normalization factors of Dyck walks are generated by a Jacobi matrix \(T\) with zero diagonal, because a Dyck walk has no flat steps. Then \(-\lambda\) is an eigenvalue together with the Perron eigenvalue \(\lambda\), the argument on \cite[p.~50]{wl} that excludes \(-\lambda\) by means of the positive diagonal does not apply, and powers of \(T\) do not converge to a rank-one matrix. We prove a parity-resolved relative rank-one estimate (Theorem~\ref{thm:rank-one}). Its proof uses an exact scaling relation of the Doob-transform coefficients (Lemma~\ref{lem:coeff}), which makes the barrier argument independent of the chain length and of \(s\). Normalization factors vanish off one parity class, and the parity classes match exactly where the estimate is used (\S\ref{sec:parity}).
\item \emph{There are no flat steps.} The lowering maps of \cite[Lemma~5.9 and \S\S5.3, 6.2]{wl} flatten a matched pair and exchange a flat step with an unbalanced step. We replace them by three maps on Dyck walks (Lemmas~\ref{lem:phi}, \ref{lem:psi} and~\ref{lem:theta}). The first is a cyclic shift. It cannot always reach the class that the Motzkin map reaches, so its target is a union of two classes, and the resulting estimate is summed differently (Proposition~\ref{prop:first}). The second lowers the interface height by two instead of one. The third requires a new layering of the walks, by the number of down-steps in one block.
\end{enumerate}
Everything else is taken from \cite{wl} as stated or with a proof that applies verbatim; Section~\ref{sec:assembly} lists these statements with locators and the properties of the model that their proofs use. Lemmas~\ref{lem:ground} and~\ref{lem:boundary} adapt \cite[Lemmas~2.2 and~2.3]{wl}, with full proofs. The new maps were also checked exhaustively on small chains, and the rank-one estimate numerically, by the ancillary script described in Remark~\ref{rem:checks}; these checks are not used in the proofs.

\subsection{Conventions}\label{sec:conv}
Constants depend only on \(s\) and \(t\) unless said otherwise; \(s\ge1\) and \(t\in(0,1)\) are fixed from Section~\ref{sec:rank-one} on. We cite \cite{wl} by its own numbering and printed page numbers. Two global conventions govern the transfer of statements from \cite{wl}.
\begin{enumerate}
\item[(C1)] \emph{Weights.} Wang and Lemm attach the amplitude \(t^{A(w)}\) to a walk, so squared amplitudes are \(t^{2A(w)}\). The Fredkin ground states carry \(t^{\cA(w)/2}\), with squared amplitude \(t^{\cA(w)}\). Hence a bound of \cite{wl} by a ratio \(t^{2\Delta}\) of squared amplitudes reads \(t^{\Delta}\) here.
\item[(C2)] \emph{Empty sectors.} A Fredkin sector \(\cG^I_{\alpha,\beta}\) is empty unless \(|I|-|\alpha|-|\beta|\) is even. Every sum, supremum and family indexed by sector or interface labels ranges over non-empty sectors only, and normalized states are defined only for non-empty sectors. This applies in particular to \cite[(5.1), (5.3), (5.7)--(5.10)]{wl}, to \cite[(7.26)--(7.41) and Lemma~7.8]{wl} (see \S\ref{sec:parity}), and to the third bound of \cite[(A.2)]{wl}, where the supremum over \(0\le r<bk\) runs over the \(r\) of the parity for which the sector is non-empty.
\end{enumerate}

\section{Walks and open-chain ground states}\label{sec:walks}

\subsection{Coloured walks}
Let \(I\) be an interval of \(\ell\) consecutive sites. A walk on \(I\) is a word \(w=w_1\cdots w_\ell\) in the letters \(\up^c,\dn^c\), \(c\in[s]\). Its vertex heights \(h_0,\dots,h_\ell\) have increments \(+1\) at up-steps and \(-1\) at down-steps and are normalized by \(\min_i h_i=0\) (the minimal-height convention of \cite{alm,wl}); step \(i\) runs from vertex \(i-1\) to vertex \(i\). Steps are matched as parentheses, ignoring colours: a down-step is matched to the nearest unmatched up-step on its left. A matched (balanced) pair \((x,y)\) has the walk strictly above the start height of \(x\) between \(x\) and \(y\), so a matched pair never encloses an unmatched step. The unmatched down-steps precede the unmatched up-steps, a down-step is unmatched exactly when it reaches a new strict minimum, and \(h_0=p\), \(h_\ell=q\) for \(p\) unmatched down-steps and \(q\) unmatched up-steps. Their colour words, read from left to right, are \(\alpha\in[s]^p\) and \(\beta\in[s]^q\). The walk is \emph{properly coloured} if both steps of every matched pair have the same colour. A peak is an adjacent pair \(\up^a\dn^b\); it is always matched.

Let \(\cG^I_{\alpha,\beta}\) be the set of properly coloured walks on \(I\) with unbalanced colour words \((\alpha,\beta)\). It is non-empty if and only if \(p+q\le\ell\) and \(\ell-p-q\) is even. The area is
\[
\cA(w):=\sum_{i=1}^{\ell}\frac{h_{i-1}+h_i}{2}=\sum_{i=0}^{\ell}h_i-\frac{p+q}{2}.
\]
For a set \(Z\) of walks on \(I\) put
\[
\ket{Z}:=\sum_{w\in Z}t^{\cA(w)/2}\ket{w},\qquad \cN(Z):=\langle Z|Z\rangle=\sum_{w\in Z}t^{\cA(w)},\qquad \hatket{Z}:=\cN(Z)^{-1/2}\ket{Z}\ \ (Z\ne\emptyset).
\]
For balanced walks \(\cA(w)=A(w)\), so \(\ket{\cG^{[1,2n]}_{\emptyset,\emptyset}}\) is proportional to \eqref{eq:GS}. Recolouring the unmatched steps is an area-preserving bijection between sectors with the same \((p,q)\), so \(M^I_{p,q}:=\cN(\cG^I_{\alpha,\beta})\) depends only on \(\ell=|I|\) and \((p,q)\); we write \(M^\ell_{p,q}\). Reversing a walk and exchanging \(\up^a\leftrightarrow\dn^a\) maps \(\cG^\ell_{\alpha,\beta}\) bijectively onto \(\cG^\ell_{\rev\beta,\rev\alpha}\) and preserves the area; here \(\rev\eta\) is the word \(\eta\) read backwards.

For an interval \(I\) with \(|I|\ge2\), let \(H_I\) be the sum of the terms of \(H_F\) and \(H_X\) supported in \(I\), and \(\Pi_I\) the orthogonal projection onto \(\ker H_I\).

\begin{lemma}[open-chain ground spaces; adapts {\cite[Lemma~2.2]{wl}}]\label{lem:ground}
For every interval \(I\) with \(|I|\ge2\),
\[
\ker H_I=\bigoplus_{(\alpha,\beta)}\C\,\ket{\cG^I_{\alpha,\beta}},
\]
an orthogonal sum over all \(\alpha\in[s]^p\), \(\beta\in[s]^q\) with \(p+q\le|I|\) and \(|I|-p-q\) even. Moreover:
\begin{enumerate}
\item[(i)] the off-diagonal matrix elements of \(H_I\) in the basis of walks connect only walks related by one \emph{move}: a peak hops over one neighbouring step, \(\up^{a}(\up^{b}\dn^{c})\leftrightarrow(\up^{b}\dn^{c})\up^{a}\) or \((\up^{a}\dn^{b})\dn^{c}\leftrightarrow\dn^{c}(\up^{a}\dn^{b})\), or a peak \(\up^a\dn^a\) is recoloured to \(\up^b\dn^b\). Moves preserve the matching of all steps, the words \((\alpha,\beta)\), and whether a walk is properly coloured;
\item[(ii)] two walks of \(\cG^I_{\alpha,\beta}\) are connected by moves inside \(I\);
\item[(iii)] no vector of \(\ker H_I\) has a non-zero amplitude on an improperly coloured walk.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The term \(\ket{\phi^A}\bra{\phi^A}\) connects \(\up^{c_1}\up^{c_2}\dn^{c_3}\) with \(\up^{c_2}\dn^{c_3}\up^{c_1}\), in which the peak \(\up^{c_2}\dn^{c_3}\) has hopped over \(\up^{c_1}\); the term \(\ket{\phi^B}\bra{\phi^B}\) connects \(\up^{c_1}\dn^{c_2}\dn^{c_3}\) with \(\dn^{c_3}\up^{c_1}\dn^{c_2}\), a hop of the peak \(\up^{c_1}\dn^{c_2}\) over \(\dn^{c_3}\). The mismatch part of \(H_X\) is diagonal, and its recolouring part connects \(\up^{c}\dn^{c}\) with \(\up^{c'}\dn^{c'}\). A peak is a matched pair and is transparent to the matching of the other steps, so moves preserve all matchings, the unmatched steps with their colours, and the colours of every matched pair other than a recoloured peak, whose two colours stay equal. In each hop the higher of the two walks (\(\up\up\dn\) or \(\up\dn\dn\)) has one vertex raised by exactly \(2\), and in the lower walk that vertex takes a height attained by another vertex of the window, so the minimum is unchanged and \(\cA\) differs by exactly \(2\).

Since \(H_I\) is a sum of positive semidefinite terms, \(\psi\in\ker H_I\) if and only if every term annihilates \(\psi\). For real \(t\), \(\langle\phi^{A}|\psi\rangle=0\) reads \(\psi(\up^{c_1}\up^{c_2}\dn^{c_3}\cdots)=t\,\psi(\up^{c_2}\dn^{c_3}\up^{c_1}\cdots)\) in every context, and similarly for \(\phi^B\): the higher walk has amplitude \(t\) times that of the lower one. The recolouring part annihilates \(\psi\) if and only if \(\psi\) does not depend on the common colour of any peak \(\up^c\dn^c\), and the mismatch part if and only if \(\psi\) vanishes on every walk with a peak \(\up^a\dn^b\), \(a\ne b\). By (i), \(\ker H_I\) is the direct sum of its restrictions to the classes of walks connected by moves.

(ii) Let \(w\in\cG^I_{\alpha,\beta}\) have \(m\) matched pairs; we connect it to \(g:=\dn^{\alpha}(\up^1\dn^1)^m\up^{\beta}\) by induction on \(m\), where \(\dn^\alpha\) and \(\up^\beta\) denote the unmatched steps with their colours. For \(m=0\) the walk is \(g\). For \(m\ge1\), an innermost matched pair encloses nothing and is therefore a peak. It can hop to the right over any step, by the moves in (i), and we move it to the right end of \(I\). The first \(|I|-2\) sites then carry a walk of \(\cG_{\alpha,\beta}\) with \(m-1\) pairs, which the induction hypothesis connects by moves inside these sites to \(\dn^\alpha(\up^1\dn^1)^{m-1}\up^\beta\). Finally the last peak hops to the left across \(\up^\beta\) and is recoloured. Conversely every walk connected to \(g\) lies in \(\cG^I_{\alpha,\beta}\), by (i). The class of \(g\) is therefore \(\cG^I_{\alpha,\beta}\), and by (i) every kernel vector supported on it is proportional to \(\ket{\cG^I_{\alpha,\beta}}\). The amplitudes \(t^{\cA/2}\) satisfy all the relations above, because hops change \(\cA\) by \(2\) and recolouring does not change it, and properly coloured walks have no mismatched peak. So \(\ket{\cG^I_{\alpha,\beta}}\in\ker H_I\).

(iii) Let \(w\) be improperly coloured and choose a mismatched pair \(\up^a\cdots\dn^b\), \(a\ne b\), that encloses no other mismatched pair. Its interior is a balanced, properly coloured word; while it is non-empty, it contains a peak, which hops to the left step by step until it has passed \(\up^a\). After finitely many moves \(\up^a\dn^b\) is a peak, and the mismatch term forces the amplitude of that walk to vanish. Since \(t\ne0\), each relation in (i) propagates a zero amplitude across one move, so the amplitude vanishes on the whole class.

Distinct sectors have disjoint supports, which gives orthogonality.
\end{proof}

Write \(\Pio:=\Pi_{[1,2n]}\) and \(\Pib:=\hatket{\cG_{\emptyset,\emptyset}}\langle\widehat{\cG}_{\emptyset,\emptyset}|\) on \([1,2n]\).

\begin{lemma}[boundary estimate; adapts {\cite[Lemma~2.3]{wl}}]\label{lem:boundary}
On \((\C^{2s})^{\otimes2n}\), \(\ \Pio H_\partial\Pio\ \ge\ (1-t^2)\,(\Pio-\Pib)\).
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~2.3, pp.~9--10]{wl}. \(H_\partial\) is diagonal in the basis of walks, and distinct sectors have disjoint supports, so the compression of \(H_\partial\) to \(\ker\Hopen\) is diagonal in the sector decomposition of Lemma~\ref{lem:ground}. It annihilates the balanced sector, since a Dyck walk starts with an up-step and ends with a down-step. Fix \((\alpha,\beta)\ne(\emptyset,\emptyset)\), and suppose first \(p\ge1\). Let \(B\) be the weight \(\sum t^{\cA(w)}\) of the walks of \(\cG_{\alpha,\beta}\) whose first letter is \(\dn^{a_1}\), the first unmatched down-step. A walk whose first unmatched down-step sits at position \(j+1\) has the form \(w_L\dn^{a_1}w_R\) with \(w_L\) a balanced properly coloured walk of length \(j\), so \(j\) is even. The map \(w_L\dn^{a_1}w_R\mapsto\dn^{a_1}w_Lw_R\) is injective for fixed \(j\), stays in the sector, keeps the minimum height \(0\), and lowers each of the \(j\) trapezoids under \(w_L\) by one, so it lowers \(\cA\) by \(j\). Hence the walks with this \(j\) have weight at most \(t^{j}B\), and
\[
\cN(\cG_{\alpha,\beta})\le B\Bigl(1+\sum_{j\ge2\ \mathrm{even}}t^{j}\Bigr)=\frac{B}{1-t^2}\le\frac{\langle\cG_{\alpha,\beta}|H_\partial|\cG_{\alpha,\beta}\rangle}{1-t^2}.
\]
If \(p=0\) then \(q\ge1\), and the mirror argument with the last unmatched up-step and the right boundary term gives the same bound.
\end{proof}

By Lemmas~\ref{lem:ground} and~\ref{lem:boundary}, \(\ker H=\ker\Hopen\cap\ker H_\partial=\C\ket{GS}\).

\begin{lemma}[reduction to the open chain; {\cite[Lemma~2.4, p.~11]{wl}}]\label{lem:reduction}
If there is \(\gamma_0>0\) such that \(\Hopen\ge\gamma_0(I-\Pio)\) on \(2n\) sites for every \(n\ge2\), then there is \(\gamma=\gamma(\gamma_0,t)>0\) such that \(H\ge\gamma(I-\ket{GS}\bra{GS})\) for every \(n\ge2\).
\end{lemma}

\begin{proof}
The proof of \cite[Lemma~2.4]{wl} applies verbatim. It uses only the boundary estimate (Lemma~\ref{lem:boundary}), the fact that \(H_\partial\) is a sum of two orthogonal projections, so \(\|H_\partial\|\le2\), and the projection lemma of Kempe, Kitaev and Regev \cite{kkr} in the form used in \cite{alm} for the proof of their Theorem~1.1.
\end{proof}

\section{The finite-size criterion}\label{sec:criterion}

\begin{theorem}[{\cite[Assumption~4.1 and Theorem~4.3, p.~14]{alm}; \cite[Theorem~3.1, p.~12]{wl}}]\label{thm:fsc}
Let \(\widetilde H_m=\sum_{i=1}^{m-1}\widetilde h_{i,i+1}\) be a nearest-neighbour, translation-invariant Hamiltonian on an open chain of \(m\) sites, with \(\widetilde h_{i,i+1}\ge0\) acting on sites \(i,i+1\), and frustration free; let \(\widetilde G_{[a,b]}\) be the orthogonal projection onto \(\ker\sum_{i=a}^{b-1}\widetilde h_{i,i+1}\). If there is a positive integer \(\kappa\) with
\(\|\widetilde G_{[\kappa+1,3\kappa]}\widetilde G_{[1,2\kappa]}-\widetilde G_{[1,3\kappa]}\|<\tfrac12\), then there is \(\widetilde c>0\) such that the spectral gap of \(\widetilde H_m\) is at least \(\widetilde c\) for all \(m\ge2\).
\end{theorem}

The Fredkin interaction has range three, so we group sites in pairs. Super-site \(i\) consists of the sites \(2i-1,2i\), and the window \(W_i:=\{2i-1,2i,2i+1,2i+2\}\) consists of the super-sites \(i,i+1\). By a \emph{term} of \(\Hopen\) we mean one summand of \(H_F\) (the operator on a triple \(\{j-1,j,j+1\}\), summed over colours) or one summand of \(H_X\) (the operator on a pair \(\{j,j+1\}\)). Let \(\widetilde h_{i,i+1}\) be the sum of the terms supported in \(W_i\).

\begin{lemma}\label{lem:blocking}
The operators \(\widetilde h_{i,i+1}\ge0\) act on the super-sites \(i,i+1\), each is the translate of \(\widetilde h_{1,2}\) by \(2(i-1)\) sites, and \(\widetilde H_m:=\sum_{i=1}^{m-1}\widetilde h_{i,i+1}\) is frustration free. For super-sites \(a<b\), the operator \(\widetilde H_{[a,b]}:=\sum_{i=a}^{b-1}\widetilde h_{i,i+1}\) satisfies \(H_{[2a-1,2b]}\le\widetilde H_{[a,b]}\le2H_{[2a-1,2b]}\); in particular \(\widetilde G_{[a,b]}=\Pi_{[2a-1,2b]}\).
\end{lemma}

\begin{proof}
A triple \(\{2i-1,2i,2i+1\}\) or \(\{2i,2i+1,2i+2\}\) lies in \(W_i\) and in no other window; a pair \(\{2i,2i+1\}\) lies only in \(W_i\); a pair \(\{2i-1,2i\}\) lies in \(W_{i-1}\) and \(W_i\) when both exist. A term supported in the sites \([2a-1,2b]\) therefore lies in at least one and at most two windows \(W_i\) with \(a\le i\le b-1\), which gives the two operator inequalities, and the kernels agree because all terms are positive semidefinite. The window \(W_i\) contains the same pattern of terms for every \(i\), which gives translation invariance. Frustration freeness holds because \(\ker\widetilde H_m=\ker H_{[1,2m]}\ne\{0\}\) by Lemma~\ref{lem:ground}.
\end{proof}

\begin{corollary}\label{cor:criterion}
If for some even \(k\ge2\)
\begin{equation}\label{eq:criterion}
\bigl\|\Pi_{[k+1,3k]}\Pi_{[1,2k]}-\Pi_{[1,3k]}\bigr\|<\tfrac12
\end{equation}
(site intervals), then there is \(\gamma_0>0\) with \(\Hopen\ge\gamma_0(I-\Pio)\) on \(2n\) sites for every \(n\ge2\).
\end{corollary}

\begin{proof}
Put \(\kappa=k/2\). By Lemma~\ref{lem:blocking}, \(\widetilde G_{[\kappa+1,3\kappa]}=\Pi_{[k+1,3k]}\), \(\widetilde G_{[1,2\kappa]}=\Pi_{[1,2k]}\) and \(\widetilde G_{[1,3\kappa]}=\Pi_{[1,3k]}\), so Theorem~\ref{thm:fsc} gives \(\widetilde H_n\ge\widetilde c\,(I-\widetilde G_{[1,n]})\) for all \(n\ge2\). Since \(\widetilde G_{[1,n]}=\Pio\) and \(\Hopen\ge\frac12\widetilde H_n\), we may take \(\gamma_0=\widetilde c/2\).
\end{proof}

From now on \(k\) denotes a block length in sites and is even. Write \(E_k:=\Pi_{[1,2k]}-\Pi_{[1,3k]}\). For an interval \(S\) let \(P^S_{\mathrm{prop}}\) be the diagonal projection onto the span of the properly coloured walks on \(S\), \(P^S_{\mathrm{imp}}:=I-P^S_{\mathrm{prop}}\), and \(\cH^S_{\alpha,\beta}\) the span of the walks in \(\cG^S_{\alpha,\beta}\).

\begin{proposition}[sector structure; {\cite[Proposition~3.3, Lemma~3.4, Proposition~3.5, pp.~14--16]{wl}}]\label{prop:sectors}
Let \(I\subseteq S\) be intervals.
\begin{enumerate}
\item[(a)] \(\Pi_I\) has no matrix elements between \(\cH^S_{\alpha,\beta}\) and \(\cH^S_{\alpha',\beta'}\) for \((\alpha,\beta)\ne(\alpha',\beta')\).
\item[(b)] \(\Pi_I\) commutes with \(P^S_{\mathrm{prop}}\).
\item[(c)] \(\|\Pi_{[k+1,3k]}E_k\|=\max\{\|\Pi_{[k+1,3k]}E_kP_{\mathrm{prop}}\|,\|\Pi_{[k+1,3k]}E_kP_{\mathrm{imp}}\|\}\), with \(P_{\mathrm{prop}}=P^{[1,3k]}_{\mathrm{prop}}\), \(P_{\mathrm{imp}}=P^{[1,3k]}_{\mathrm{imp}}\), and
\[
\|\Pi_{[k+1,3k]}E_kP_{\mathrm{prop}}\|^2=\sup_{\alpha,\beta}\ \sup\Bigl\{\langle\phi|\Pi_{[k+1,3k]}|\phi\rangle:\ \phi\in\cH^{[1,3k]}_{\alpha,\beta}\cap\operatorname{range}E_k,\ \|\phi\|=1\Bigr\}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:ground}, \(\Pi_I=\sum\hatket{\cG^I_{\gamma,\delta}}\langle\widehat{\cG}^I_{\gamma,\delta}|\), so \(\langle w'|\Pi_I|w\rangle\ne0\) only if \(w,w'\) agree outside \(I\) and their restrictions to \(I\) lie in one local sector; by Lemma~\ref{lem:ground}(ii) the restrictions are then connected by moves inside \(I\), and these are moves of the walks on \(S\). By Lemma~\ref{lem:ground}(i) such moves preserve \((\alpha,\beta)\) and proper colouring on \(S\). This gives (a) and (b); in \cite{wl}, (b) is proved with flat-step moves, and the argument just given replaces that proof. Part (c) is proved in \cite[Proposition~3.5]{wl} from (a), (b) and frustration freeness only.
\end{proof}

\section{The parity-resolved rank-one estimate}\label{sec:rank-one}

This section proves Theorem~\ref{thm:rank-one}, the Fredkin replacement for \cite[Lemma~8.4, p.~56]{wl}. Its structure follows \cite[\S8]{wl}; Lemmas~\ref{lem:perron}, \ref{lem:coeff} and~\ref{lem:ratio} differ from their Motzkin counterparts, and we give full proofs. Throughout, \(s\ge1\) and \(t\in(0,1)\) are fixed, \(M^\ell_{p,q}\) is as in Section~\ref{sec:walks}, \(M^0_{0,0}=1\), and \(M\) with a negative index is \(0\).

\subsection{Recursion and transfer matrix}

\begin{lemma}[adapts {\cite[Lemma~8.1, p.~47]{wl}}]\label{lem:recursion}
For \(\ell\ge0\) and \(p\ge0\),
\begin{align*}
M^{\ell+1}_{p,0}&=s\,t^{1/2}M^{\ell}_{p,1}+t^{\ell+1/2}M^{\ell}_{p-1,0},\\
M^{\ell+1}_{p,q}&=s\,t^{q+1/2}M^{\ell}_{p,q+1}+t^{q-1/2}M^{\ell}_{p,q-1}\qquad(q\ge1),
\end{align*}
and \(M^\ell_{p,q}=M^\ell_{q,p}\).
\end{lemma}

\begin{proof}
Write \(w\in\cG^{\ell+1}_{\alpha,\beta}\) as \(w=w'x\) with \(x\) its last step. If \(x\) is a matched down-step, it is matched to the last unmatched up-step of \(w'\), and \(w'\) attains height \(0\) (otherwise \(x\) would reach a new strict minimum); thus \(w'\in\cG^\ell_{\alpha,\beta c}\), where \(c\) is the colour of \(x\), the heights of \(w'\) are those of \(w\), and \(x\) adds the trapezoid \(q+\frac12\). Conversely appending \(\dn^c\) to a walk of \(\cG^\ell_{\alpha,\beta c}\) gives such a \(w\); summing over \(c\) gives \(s\,t^{q+1/2}M^\ell_{p,q+1}\). If \(x\) is an up-step, then \(q\ge1\), \(x\) is the last unmatched up-step, \(w'\in\cG^\ell_{\alpha,\beta'}\) with \(\beta'\) the word \(\beta\) without its last letter, and the trapezoid is \(q-\frac12\). If \(x\) is an unmatched down-step, it reaches a new strict minimum, so \(q=0\) and \(w'\), read in its own minimal-height convention, lies one unit lower; then \(w'\in\cG^\ell_{\alpha',\emptyset}\) with \(\alpha'\) the word \(\alpha\) without its last letter, and \(\cA(w)=\cA(w')+\ell+\frac12\). There is no colour sum in the last two cases. Symmetry follows from the reversal bijection of Section~\ref{sec:walks}.
\end{proof}

Put \(\widetilde M^\ell_{p,q}:=s^{(p+q)/2}M^\ell_{p,q}\). Let \(T\) be the symmetric operator on \(\ell^2(\Z_{\ge0})\) with
\[
T_{q,q+1}=T_{q+1,q}=\sqrt{s}\,t^{q+1/2}\quad(q\ge0),\qquad\text{all other entries }0,
\]
and let \(T^{(\ell)}\) be its principal \((\ell+1)\times(\ell+1)\) truncation (indices \(0,\dots,\ell\)). In contrast with \cite[(8.5)]{wl}, the diagonal of \(T\) vanishes. Lemma~\ref{lem:recursion} becomes, with \(x^{(j)}_p:=(\widetilde M^j_{p,0},\dots,\widetilde M^j_{p,\ell})^{\mathsf T}\) and \(0\le j<\ell\),
\[
x^{(j+1)}_p=T^{(\ell)}x^{(j)}_p+\sqrt{s}\,t^{j+1/2}\,\widetilde M^j_{p-1,0}\,e_0 ,
\]
since \(\widetilde M^j_{p,q}=0\) for \(q>j\), so that truncation at \(\ell\) changes nothing. Exactly as in \cite[(8.10)--(8.13)]{wl} this gives, for \(0\le j\le\ell\) and \(0\le q\le\ell\),
\begin{equation}\label{eq:D0}
\widetilde M^j_{0,q}=\bigl((T^{(\ell)})^j\bigr)_{0,q},\qquad
\widetilde M^\ell_{p,q}=\sqrt s\sum_{j=p-1}^{\ell-1}t^{j+1/2}\,\widetilde M^j_{p-1,0}\,\bigl((T^{(\ell)})^{\ell-1-j}\bigr)_{q,0}\quad(p\ge1),
\end{equation}
with \(\widetilde M^j_{p-1,0}=\widetilde M^j_{0,p-1}=((T^{(\ell)})^j)_{0,p-1}\).

\emph{Bipartiteness.} With \(P:=\operatorname{diag}((-1)^q)\) one has \(PTP=-T\) and \(PT^{(\ell)}P=-T^{(\ell)}\). Since \(T\) connects only neighbouring indices, \((T^m)_{a,b}=0\) unless \(m\equiv a+b\pmod 2\). In the second formula of \eqref{eq:D0}, only \(j\equiv p-1\pmod2\) contributes, and then \(\ell-1-j\equiv q\) whenever \(\ell-p-q\) is even.

\subsection{Perron data}

\begin{lemma}[replaces {\cite[Lemma~8.2, p.~49]{wl}}]\label{lem:perron}
There are \(\ell_*\in\N\), \(\rho\in(0,1)\) and \(c_*>0\) such that for every \(\ell\ge\ell_*\), with \(\lambda_\ell\) the largest eigenvalue of \(T^{(\ell)}\) and \(u_\ell>0\) its unit eigenvector:
\begin{enumerate}
\item[(i)] \(\lambda_\ell\) and \(-\lambda_\ell\) are simple eigenvalues of \(T^{(\ell)}\), with eigenvectors \(u_\ell\) and \(Pu_\ell\);
\item[(ii)] \(u_\ell(0)\ge c_*\);
\item[(iii)] every other eigenvalue \(\mu\) of \(T^{(\ell)}\) satisfies \(|\mu|\le\rho\lambda_\ell\);
\item[(iv)] \(2u_\ell(0)^2\le1\).
\end{enumerate}
\end{lemma}

\begin{proof}
For every \(\ell\ge1\), \(T^{(\ell)}\) is a Jacobi matrix with positive off-diagonal entries. By Perron--Frobenius, \(\lambda_\ell>0\) is simple with a positive eigenvector. Every eigenvalue of such a matrix is simple, because row \(0\) and the three-term recurrence determine an eigenvector from its first coordinate. Since \(PT^{(\ell)}P=-T^{(\ell)}\), \(Pu_\ell\) is an eigenvector for \(-\lambda_\ell\); this proves (i). The vectors \(u_\ell\) and \(Pu_\ell\) are orthonormal, and both have \(0\)-th coordinate \(u_\ell(0)\), so Bessel's inequality for \(e_0\) gives (iv).

The infinite matrix \(T\) has square-summable entries (\(\sum_q2st^{2q+1}<\infty\)), so it is Hilbert--Schmidt, hence compact; it is self-adjoint with non-negative entries. Put \(\lambda:=\|T\|>0\) (for this, \(T\ne0\) suffices; the bound \(\lambda\ge1\) obtained in \cite{wl} from the diagonal entry \(T_{0,0}=1\) is not needed). As in \cite[p.~50]{wl}: a real unit eigenvector \(v\) for an eigenvalue of modulus \(\lambda\) gives \(\lambda=|\langle v,Tv\rangle|\le\langle|v|,T|v|\rangle\le\lambda\), so \(\lambda\) is the top of the spectrum and \(T|v|=\lambda|v|\). A zero coordinate of \(|v|\) would force its neighbours to vanish, so \(u:=|v|>0\) entrywise. Eigenspaces of \(T\) are at most one-dimensional by the same recurrence argument, and \(PTP=-T\) shows that \(-\lambda\) is an eigenvalue with eigenvector \(Pu\). The argument of \cite[p.~50]{wl} that excludes \(-\lambda\) uses the positive diagonal of the Motzkin transfer matrix; here exactly the two eigenvalues \(\pm\lambda\) have modulus \(\lambda\). The non-zero spectrum of a compact self-adjoint operator consists of eigenvalues that accumulate only at \(0\), so
\[
\nu:=\sup\{|\mu|:\mu\in\operatorname{Spec}(T)\setminus\{\lambda,-\lambda\}\}<\lambda .
\]
Let \(P_\ell\) be the projection onto the span of \(e_0,\dots,e_\ell\) and \(\widehat T_\ell:=P_\ell TP_\ell\), which acts as \(T^{(\ell)}\) on the range of \(P_\ell\) and as \(0\) on its complement. Then \(\|\widehat T_\ell-T\|\le\|\widehat T_\ell-T\|_{\mathrm{HS}}\to0\). By the argument of \cite[(8.20) and the following paragraph]{wl}, which uses only that \(\lambda\) is a simple isolated eigenvalue (here \(\operatorname{dist}(\lambda,\operatorname{Spec}(T)\setminus\{\lambda\})\ge\min\{2\lambda,\lambda-\nu\}>0\)): \(\lambda_\ell\to\lambda\) and \(u_\ell\to u\) in \(\ell^2\), with \(u_\ell\) extended by zero. In particular \(u_\ell(0)\to u(0)>0\), and (ii) holds with \(c_*:=u(0)/2\) for large \(\ell\). For (iii), let \(R=\ket{u}\bra{u}\), \(R'=\ket{Pu}\bra{Pu}\), \(R_\ell=\ket{u_\ell}\bra{u_\ell}\), \(R'_\ell=\ket{Pu_\ell}\bra{Pu_\ell}\). The largest modulus of an eigenvalue of \(T^{(\ell)}\) other than \(\pm\lambda_\ell\) is \(\|\widehat T_\ell-\lambda_\ell R_\ell+\lambda_\ell R'_\ell\|\), and \(\|T-\lambda R+\lambda R'\|=\nu\). The difference of the two operators tends to \(0\) in norm, because \(\widehat T_\ell\to T\), \(\lambda_\ell\to\lambda\), \(R_\ell\to R\) and \(R'_\ell\to R'\). Fix \(\rho\in(\nu/\lambda,1)\); then (iii) holds for all large \(\ell\), and we choose \(\ell_*\) accordingly.
\end{proof}

For \(\ell\ge\ell_*\) write \(Q_\ell:=I-R_\ell-R'_\ell\) on \(\C^{\ell+1}\). The spectral decomposition of \(T^{(\ell)}\) gives, for \(m\ge0\) and \(0\le q\le\ell\),
\begin{equation}\label{eq:spectral}
\bigl((T^{(\ell)})^m\bigr)_{0,q}=\lambda_\ell^m\,u_\ell(0)u_\ell(q)\bigl(1+(-1)^{m+q}\bigr)+\bigl(Q_\ell (T^{(\ell)})^mQ_\ell\bigr)_{0,q}.
\end{equation}

\subsection{The Doob-transform coefficients}
Fix \(\ell\ge1\) and abbreviate \(T=T^{(\ell)}\), \(\lambda=\lambda_\ell\), \(u=u_\ell\). Define
\[
a_q:=\frac{T_{q-1,q}\,u(q-1)}{\lambda\,u(q)}\ \ (1\le q\le\ell),\qquad
c_q:=\frac{T_{q,q+1}\,u(q+1)}{\lambda\,u(q)}\ \ (0\le q<\ell),\qquad c_\ell:=0 .
\]

\begin{lemma}[replaces {\cite[(8.22)--(8.29)]{wl}}]\label{lem:coeff}
\(c_0=1\); \(a_q+c_q=1\) for \(1\le q\le\ell\); and \(0\le c_q\le t^{2q}\) for \(0\le q\le\ell\). In particular \(a_q\ge1-t^{2}\) for \(1\le q\le\ell\).
\end{lemma}

\begin{proof}
Row \(0\) of \(Tu=\lambda u\) reads \(T_{0,1}u(1)=\lambda u(0)\), that is \(c_0=1\); row \(q\ge1\) reads \(a_q+c_q=1\). Since \(u>0\), all \(a_q>0\), so \(c_q\in[0,1)\) for \(q\ge1\). For \(0\le q<\ell\), \(a_{q+1}c_q=T_{q,q+1}^2/\lambda^2=st^{2q+1}/\lambda^2\), hence
\[
c_q=f_q(c_{q+1}),\qquad f_q(x):=\frac{st^{2q+1}/\lambda^2}{1-x}\quad(0\le x<1),\qquad f_{q+1}=t^2f_q .
\]
We show \(c_{q+1}\le t^2c_q\) for \(0\le q\le\ell-1\) by descending induction. For \(q=\ell-1\) it holds because \(c_\ell=0\). If \(c_{q+2}\le t^2c_{q+1}\) for some \(q\le\ell-2\), then \(c_{q+2}\le c_{q+1}\), and since \(f_q\) is increasing,
\[
c_q=f_q(c_{q+1})\ge f_q(c_{q+2})=t^{-2}f_{q+1}(c_{q+2})=t^{-2}c_{q+1}.
\]
Iterating from \(c_0=1\) gives \(c_q\le t^{2q}\).
\end{proof}

\subsection{A uniform ratio estimate}
For \(\ell\ge\ell_*\), \(m\ge0\) and \(0\le q\le\ell\) with \(m\equiv q\pmod2\) define
\[
r_m(q):=\frac{\bigl((T^{(\ell)})^m\bigr)_{0,q}}{2u_\ell(0)u_\ell(q)\lambda_\ell^m}-1 .
\]
By \eqref{eq:spectral}, the factor \(2\) records the contributions of \(\lambda_\ell\) and \(-\lambda_\ell\) on the allowed parity class.

\begin{lemma}[replaces {\cite[Lemma~8.3, p.~51]{wl}}]\label{lem:ratio}
There are \(K<\infty\) and \(\eta_0\in(0,1)\) such that for every \(\eta\in[\max\{\eta_0,\rho\},1)\), every \(\ell\ge\ell_*\), every \(m\ge0\) and every \(0\le q\le\ell\) with \(m\equiv q\pmod 2\),
\[
|r_m(q)|\le K\eta^{\,m-q}.
\]
\end{lemma}

\begin{proof}
Fix \(\ell\ge\ell_*\) and abbreviate as before.

(a) \emph{Recursion.} For \(m\ge1\) and \(1\le q\le\ell\), \((T^m)_{0,q}=(T^{m-1})_{0,q-1}T_{q-1,q}+(T^{m-1})_{0,q+1}T_{q+1,q}\), the second term being absent for \(q=\ell\). Dividing by \(2u(0)u(q)\lambda^m\) and using \(a_q+c_q=1\) gives
\[
r_m(q)=a_q\,r_{m-1}(q-1)+c_q\,r_{m-1}(q+1),
\]
which is \cite[(8.30)]{wl} without the diagonal term; both indices on the right have the parity of \(m-1\).

(b) \emph{Lower boundary.} For even \(m\), \eqref{eq:spectral} and Lemma~\ref{lem:perron}(iii) give
\[
|(Q_\ell T^mQ_\ell)_{0,0}|\le(\rho\lambda)^m\|Q_\ell e_0\|^2=(\rho\lambda)^m\bigl(1-2u(0)^2\bigr),
\]
hence \(|r_m(0)|\le\rho^m/(2c_*^2)\).

(c) \emph{A barrier that depends only on \(t\).} Put \(\tau_q:=t^{2q}\) and \(z:=\eta^{-2}\ge1\). We seek numbers \(e_q\ge1\) (\(q\ge1\)) with
\[
(B_q)\qquad \frac{a_q}{e_q}+c_q\,z\,e_{q+1}\le1\qquad(1\le q<\ell);
\]
for \(q=\ell\) the analogous inequality \(a_\ell/e_\ell\le1\) is automatic. Since \(a_q=1-c_q\), \((B_q)\) is equivalent to \(c_q(z\,e_qe_{q+1}-1)\le e_q-1\). The left side is non-decreasing in \(c_q\), so by Lemma~\ref{lem:coeff} it suffices that
\[
(B'_q)\qquad \tau_q\,(z\,e_qe_{q+1}-1)\le e_q-1\qquad(q\ge1),
\]
a condition that involves neither \(\ell\) nor \(s\). Let \(Q_0:=\min\{q\ge1:t^{2q}\le1/4\}\). For \(q\ge Q_0\) put \(e_q:=1+\epsilon\tau_q\) with \(\epsilon\in(0,1]\). Then \((B'_q)\) reads \(z(1+\epsilon\tau_q)(1+\epsilon t^2\tau_q)-1\le\epsilon\), which follows from \(z(1+\epsilon/4)^2\le1+\epsilon\), that is, from \(z\le z_\epsilon:=(1+\epsilon)/(1+\epsilon/4)^2\); note \(z_\epsilon>1\) for \(0<\epsilon<8\). For \(1\le q<Q_0\) define \(e_q\) backwards by equality in \((B'_q)\),
\[
e_q:=\frac{1-\tau_q}{1-\tau_q\,z\,e_{q+1}},
\]
which is admissible while \(\tau_qze_{q+1}<1\) and gives \(e_q\ge1\) because \(ze_{q+1}\ge1\). At \((z,e_{Q_0})=(1,1)\) the recursion gives \(e_q=1\) with denominators \(1-\tau_q\ge1-t^2>0\). By continuity of these finitely many maps, there are \(z_0>1\) and \(\delta_0>0\), depending only on \(t\), such that for \(1\le z\le z_0\) and \(1\le e_{Q_0}\le1+\delta_0\) all denominators are positive and \(1\le e_q\le2\) for \(1\le q<Q_0\). Choose \(\epsilon:=\min\{1,4\delta_0\}\), so that \(e_{Q_0}\le1+\epsilon/4\le1+\delta_0\), put \(z_1:=\min\{z_0,z_\epsilon\}>1\), construct the \(e_q\) with \(z=z_1\), and set \(\eta_0:=z_1^{-1/2}\). The left side of \((B'_q)\) is increasing in \(z\), so the same \(e_q\) satisfy \((B'_q)\) for every \(z\le z_1\), that is, for every \(\eta\ge\eta_0\). Put \(L_0:=1\) and \(L_q:=\prod_{j=1}^qe_j\); then
\[
L_q\le L_{\max}:=2^{Q_0-1}\exp\bigl(\epsilon\,t^{2Q_0}/(1-t^2)\bigr).
\]

(d) \emph{Induction on \(m\).} Let \(K_1:=\max\{1,(2c_*^2)^{-1}\}\). We show \(|r_m(q)|\le K_1\eta^{m-q}L_q\) for all admissible \((m,q)\). For \(m=0\): \(r_0(0)=(2u(0)^2)^{-1}-1\in[0,K_1]\) by Lemma~\ref{lem:perron}(iv), and \(r_0(q)=-1\) for even \(q\ge2\), with \(1\le K_1\eta^{-q}L_q\). For \(m\ge1\) and \(q=0\) use (b) and \(\eta\ge\rho\). For \(m\ge1\) and \(q\ge1\), (a) and the induction hypothesis give
\[
|r_m(q)|\le K_1\eta^{m-q}\bigl(a_qL_{q-1}+c_q\eta^{-2}L_{q+1}\bigr)=K_1\eta^{m-q}L_q\Bigl(\frac{a_q}{e_q}+c_q\,z\,e_{q+1}\Bigr)\le K_1\eta^{m-q}L_q
\]
by \((B_q)\) (for \(q=\ell\) the second term is absent). Take \(K:=K_1L_{\max}\). Note that \(r_m(q)=-1\) for \(m<q\), which the bound covers.
\end{proof}

The barrier is the device of \cite[(8.31)--(8.42)]{wl}; the difference is that Lemma~\ref{lem:coeff} removes its dependence on \(\ell\) and \(s\), so that a continuity argument for one finite recursion takes the place of the argument in \cite{wl} that is uniform in \(\ell\).

\subsection{The rank-one estimate}

\begin{theorem}[parity-resolved relative rank-one estimate]\label{thm:rank-one}
For every \(s\ge1\) and \(t\in(0,1)\) there are \(C<\infty\), \(\vartheta\in(0,1)\) and \(L_0\in\N\) such that for every \(\ell\ge L_0\) there are positive numbers \(a_{\ell,p}\), \(b_{\ell,q}\) \((0\le p,q\le\ell)\) with
\[
\Bigl|\frac{M^\ell_{p,q}}{a_{\ell,p}\,b_{\ell,q}}-1\Bigr|\le C\vartheta^{\,\ell-p-q}\qquad\text{whenever } p+q\le\ell-L_0\ \text{ and }\ \ell-p-q\ \text{is even}.
\]
One may take \(b_{\ell,q}=s^{-q/2}u_\ell(q)\) and \(\vartheta=\max\{\eta_0,\rho,(1+t)/2\}\).
\end{theorem}

\begin{proof}
Let \(\vartheta\) be as stated; then \(\vartheta>t\), and Lemma~\ref{lem:ratio} applies with \(\eta=\vartheta\). Fix \(\ell\ge\ell_*\) and abbreviate \(T=T^{(\ell)}\), \(\lambda=\lambda_\ell\), \(u=u_\ell\).

For \(p=0\) put \(\widetilde a_{\ell,0}:=2u(0)\lambda^\ell\). By \eqref{eq:D0}, \(\widetilde M^\ell_{0,q}/(\widetilde a_{\ell,0}u(q))-1=r_\ell(q)\), which is at most \(K\vartheta^{\ell-q}\) in modulus.

For \(p\ge1\) let \(I_p:=\{j:p-1\le j\le\ell-1,\ j\equiv p-1\pmod2\}\), and for \(j\in I_p\)
\[
w_j:=\sqrt s\,t^{j+1/2}\,\widetilde M^j_{p-1,0}\,\lambda^{\ell-1-j}\ge0,\qquad \widetilde a_{\ell,p}:=2u(0)\sum_{j\in I_p}w_j .
\]
Here \(w_{p-1}>0\), because \(M^{p-1}_{p-1,0}>0\). By \eqref{eq:D0} and bipartiteness, for \(\ell-p-q\) even,
\begin{equation}\label{eq:average}
\frac{\widetilde M^\ell_{p,q}}{\widetilde a_{\ell,p}u(q)}-1=\frac{\sum_{j\in I_p}w_j\,r_{\ell-1-j}(q)}{\sum_{j\in I_p}w_j},
\end{equation}
since \(\ell-1-j\equiv q\) for \(j\in I_p\); this is the analogue of \cite[(8.18)]{wl}. Also \(\widetilde M^j_{p-1,0}=(T^j)_{0,p-1}=2u(0)u(p-1)\lambda^j(1+r_j(p-1))\) for \(j\in I_p\), so \(w_j=W\,t^{j+1/2}(1+r_j(p-1))\) with \(W:=2\sqrt s\,u(0)u(p-1)\lambda^{\ell-1}\). Fix an even \(L\ge2\) with \(K\vartheta^L\le\frac12\), and put \(J_0:=p-1+L\) and \(J:=\ell-1-q\); both lie in the parity class of \(I_p\). Then \(w_j\in[\frac12,\frac32]\,Wt^{j+1/2}\) for \(j\ge J_0\), and \(0\le w_j\le(1+K)Wt^{j+1/2}\) for all \(j\in I_p\). Assume \(\ell-p-q\ge L\), so that \(J-J_0=\ell-p-q-L\ge0\) and \(\sum_{j\in I_p}w_j\ge w_{J_0}\ge\frac12Wt^{J_0+1/2}\). We bound the contributions to \eqref{eq:average} of three ranges of \(j\in I_p\).
\begin{itemize}
\item \(j>J\): here \(\ell-1-j<q\), so \(r_{\ell-1-j}(q)=-1\), and the contribution is at most \(3\sum_{i\ge1}t^{J-J_0+2i}\le3t^{J-J_0}\,t^2/(1-t^2)\).
\item \(J_0\le j\le J\): \(|r_{\ell-1-j}(q)|\le K\vartheta^{J-j}\), and the contribution is at most \(3K\sum_{i\ge0}t^{2i}\vartheta^{J-J_0-2i}\le3K\vartheta^{J-J_0}/(1-(t/\vartheta)^2)\).
\item \(p-1\le j<J_0\) (at most \(L/2\) terms): the contribution is at most \(2(1+K)K\sum t^{j-J_0}\vartheta^{J-j}\le(1+K)KL\,(\vartheta/t)^L\vartheta^{J-J_0}\).
\end{itemize}
Since \(t<\vartheta\) and \(J-J_0=\ell-p-q-L\), \eqref{eq:average} is at most \(C\vartheta^{\ell-p-q}\) with
\[
C:=\vartheta^{-L}\Bigl(\frac{3t^2}{1-t^2}+\frac{3K}{1-(t/\vartheta)^2}+(1+K)KL\Bigl(\frac{\vartheta}{t}\Bigr)^{L}\Bigr)\ \ge K .
\]
Finally put \(a_{\ell,p}:=s^{-p/2}\widetilde a_{\ell,p}\), \(b_{\ell,q}:=s^{-q/2}u(q)\) and \(L_0:=\max\{\ell_*,L\}\).
\end{proof}

\begin{remark}\label{rem:wl8}
For Motzkin walks the transfer matrix of \cite[(8.5)]{wl} has the diagonal \(t^{2q}\), contributed by flat steps. This makes \(\lambda\) the only eigenvalue of maximal modulus, \cite[(8.19)]{wl}, and \cite[(8.44)]{wl} holds for all \(p+q\le\ell-L_0\). For Dyck walks \(M^\ell_{p,q}=0\) when \(\ell-p-q\) is odd, so no rank-one approximation can hold on both parity classes. Theorem~\ref{thm:rank-one} is the statement on the non-vanishing class, and the eigenvalue \(-\lambda_\ell\) only doubles the leading term there. The ancillary script (Remark~\ref{rem:checks}) evaluates the errors in Theorem~\ref{thm:rank-one}. For \(t=0.8\), \(s=2\), \(\ell=40\), the maximal relative error over \(p,q\) with \(\ell-p-q=0,4,8,\dots,36\) is \(1.2,\ 0.45,\ 0.19,\ 0.080,\ 0.032,\ 0.013,\ 5.0\cdot10^{-3},\ 1.8\cdot10^{-3},\ 6.2\cdot10^{-4},\ 2.3\cdot10^{-4}\).
\end{remark}

\section{Lowering maps for Dyck walks}\label{sec:maps}

\subsection{Setting}
We use the two-block setting of \cite[\S5]{wl}: constants \(f_L,f_R>0\) and \(0<b<\min\{f_L,f_R\}\), \(0<a_L<f_L-b\), \(0<a_R<f_R-b\) \cite[Assumption~5.2, p.~21]{wl}; for each \(k\) an interval \(S=LR\) of consecutive blocks with \(|L|=f_Lk\), \(|R|=f_Rk\) up to bounded rounding \cite[Notation~5.3]{wl}; and colour words with \(p:=|\alpha|<a_Lk\), \(q:=|\beta|<a_Rk\) (the low-imbalance range). Number the sites of \(S\) by \(1,\dots,|S|\) and put \(\varkappa:=|L|\), the cut vertex; the vertices of \(L\) are \(0,\dots,\varkappa\) and those of \(R\) are \(\varkappa,\dots,|S|\). Following \cite[\S5.1]{wl}, \(\cG^{S;LR}_{\alpha,\beta}\) is the set of walks of \(\cG^S_{\alpha,\beta}\) whose heights attain \(0\) on both vertex sets; \(\cG^{S;L,h}_{\alpha,\beta}\) (\(1\le h\le q\)) is the set of walks whose heights attain \(0\) on \(L\) and have minimum \(h\) on \(R\); \(\cG^{S;L,0}_{\alpha,\beta}:=\cG^{S;LR}_{\alpha,\beta}\); and \(\cG^{S;R}_{\alpha,\beta}\) is defined by reflection. A walk of \(\cG^{S;LR}_{\alpha,\beta}\) with cut height \(h_\varkappa=r\) is a concatenation \(w_Lw_R\) with \(w_L\in\cG^L_{\alpha,\eta}\), \(w_R\in\cG^R_{\rev\eta,\beta}\), \(\eta\in[s]^r\), and \(\cA(w)=\cA(w_L)+\cA(w_R)\) because both pieces attain the global minimum \(0\) \cite[(5.7)--(5.9)]{wl}. Let \(\cG^{S;LR,r}_{\alpha,\beta}\) be the set of these walks; it is non-empty only for \(r\equiv|L|-p\pmod2\), and \(\cN(\cG^{S;LR,r}_{\alpha,\beta})=s^rM^{L}_{p,r}M^{R}_{r,q}\).

Two facts about unbalanced steps are used, both valid for Dyck walks with the proofs of \cite{wl}. Write \(s_1,\dots,s_q\) for the unmatched up-steps from left to right. First \cite[Proposition~5.7, p.~25]{wl}: \(s_i\) runs from height \(i-1\) to height \(i\), and the walk stays at height \(\ge i\) after \(s_i\). Second \cite[Proposition~5.8, p.~26]{wl}: if \(w\in\cG^{S;L,h}_{\alpha,\beta}\), then \(s_1,\dots,s_h\) lie in \(L\) and \(s_{h+1},\dots,s_q\) lie in \(R\). The start vertex of \(s_1\) has height \(0\), and all unmatched down-steps precede it.

\begin{lemma}[weighted image bound; {\cite[Lemma~5.6, p.~25]{wl}} with (C1)]\label{lem:image}
Let \(\Phi:Z\to Z'\) be a map between finite sets of walks with \(\cA(\Phi(w))\le\cA(w)-\Delta\) for all \(w\in Z\) and at most \(N\) preimages for every element of \(Z'\). Then \(\cN(Z)\le N\,t^{\Delta}\,\cN(Z')\).
\end{lemma}

\begin{proof}
\(\cN(Z)=\sum_{w\in Z}t^{\cA(w)}\le t^{\Delta}\sum_{w\in Z}t^{\cA(\Phi(w))}\le N\,t^{\Delta}\cN(Z')\).
\end{proof}

\subsection{The first approximation}

\begin{lemma}[replaces {\cite[Lemma~5.9, p.~26]{wl}}]\label{lem:phi}
Assume \(q<|R|\) and \(0\le h<q\). There is a map
\[
\Phi_h:\ \cG^{S;L,h+1}_{\alpha,\beta}\longrightarrow\cG^{S;L,h}_{\alpha,\beta}\cup\cG^{S;L,h+1}_{\alpha,\beta}
\]
with \(\cA(\Phi_h(w))\le\cA(w)-(|R|-q+h+1)\) for every \(w\), and at most \(|S|^2\) preimages for every image. Moreover, \(\Phi_h(w)\in\cG^{S;L,h+1}_{\alpha,\beta}\) exactly when the minimum \(h+1\) of the heights of \(w\) on \(R\) is attained only at the cut vertex \(\varkappa\).
\end{lemma}

\begin{proof}
Let \(w\in\cG^{S;L,h+1}_{\alpha,\beta}\) have heights \(h_0,\dots,h_{|S|}\). The unmatched down-steps precede the first vertex of height \(0\), which lies in \(L\); so \(R\) contains at most \(q<|R|\) unbalanced steps and hence a balanced step. Let \(b_1\) be the rightmost balanced step of \(w\), at position \(i_b>\varkappa\). Every step after \(b_1\) is an unmatched up-step, and \(b_1\) is a down-step, since a balanced up-step has its partner to its right. Let \(m:=h_{i_b}\). The steps after \(b_1\) climb from \(m\) to \(q\), so by \cite[Proposition~5.7]{wl} they are \(s_{m+1},\dots,s_q\). By \cite[Proposition~5.8]{wl}, \(s_{h+1}\) lies in \(L\), at a position \(i_s\le\varkappa\), and \(m\ge h+1\) because the walk stays at height \(\ge h+1\) after \(s_{h+1}\).

\emph{Construction.} Remove the step \(s_{h+1}\) from position \(i_s\) and reinsert it directly after \(b_1\); the steps at positions \(i_s+1,\dots,i_b\) move one place to the left. Then recolour the unmatched up-steps of the result by \(\beta\), from left to right. Call the result \(\Phi_h(w)\).

\emph{Heights.} The new heights are \(h'_j=h_j\) for \(j<i_s\) and for \(j\ge i_b\), and \(h'_j=h_{j+1}-1\) for \(i_s\le j<i_b\). On the middle range \(h_{j+1}\ge h+1\), so \(h'_j\ge h\ge0\). The vertices \(j<i_s\) are unchanged and include the start vertex of \(s_1\), of height \(0\). So \(\Phi_h(w)\) is again in minimal-height normalization, with the same endpoints.

\emph{Matching and colours.} A matched pair cannot enclose the unmatched step \(s_{h+1}\), and no balanced step lies after \(b_1\). Hence the steps at positions \(i_s+1,\dots,i_b\) form complete matched pairs together with the unmatched up-steps \(s_{h+2},\dots,s_m\). Every down-step of this factor is matched inside the factor, so moving an up-step from its left to its right changes no matching; the moved step is followed only by up-steps and stays unmatched. Thus all matched pairs keep their colours, the unmatched down-steps are untouched, and after recolouring the \(q\) unmatched up-steps carry \(\beta\): \(\Phi_h(w)\in\cG^S_{\alpha,\beta}\).

\emph{Area.} With fixed endpoints, \(\cA\) changes by \(\sum_j(h'_j-h_j)=\sum_{j=i_s}^{i_b-1}(h_{j+1}-h_j-1)=(m-h-1)-(i_b-i_s)\). This is minus the number of balanced steps among positions \(i_s+1,\dots,i_b\). These positions include the \(i_b-\varkappa=|R|-(q-m)\) steps of \(R\) up to \(b_1\), of which at most \(m-h-1\) are unbalanced. The area therefore drops by at least \(|R|-q+h+1\).

\emph{Class.} The heights of \(\Phi_h(w)\) attain \(0\) on \(L\), at a vertex \(j<i_s\le\varkappa\). On \(R\) they satisfy \(h'_j\ge h\) for \(\varkappa\le j<i_b\) and \(h'_j\ge m\ge h+1\) for \(j\ge i_b\). The minimum \(h+1\) of \(w\) on \(R\) is attained in \([\varkappa,i_b]\), since the heights after \(i_b\) exceed \(m\). If it is attained at some \(y>\varkappa\), then \(h'_{y-1}=h\) with \(\varkappa\le y-1<i_b\), and \(\Phi_h(w)\in\cG^{S;L,h}_{\alpha,\beta}\) (which is \(\cG^{S;LR}_{\alpha,\beta}\) when \(h=0\)). Otherwise \(h_j\ge h+2\) for all \(j>\varkappa\), so \(h'_j\ge h+1\) on \(R\) and \(h'_\varkappa=h_{\varkappa+1}-1=h+1\): then \(\Phi_h(w)\in\cG^{S;L,h+1}_{\alpha,\beta}\). In the second case \(s_{h+1}\) need not be the last step of \(L\).

\emph{Preimages.} Given \(\Phi_h(w)\) and the pair \((i_s,i_b)\), moving the step at position \(i_b\) back to position \(i_s\) recovers the uncoloured walk. The colours of its matched pairs are read off the image, its unmatched down-steps are unchanged, and its unmatched up-steps are coloured by \(\beta\). This gives at most \(\binom{|S|}{2}\le|S|^2\) preimages.
\end{proof}

In \cite{wl}, the corresponding map exchanges \(s_{h+1}\) with a flat step and always lands in the class \(h\). For Dyck walks the second case of Lemma~\ref{lem:phi} occurs, for instance when \(R\) starts with an up-step and its minimum is attained only at the cut. The summation is adjusted as follows.

\begin{proposition}[{\cite[Lemma~5.5, p.~24]{wl}} for the Fredkin chain]\label{prop:first}
There is \(C_1<\infty\), depending only on \(f_L,f_R\), such that for all sufficiently large \(k\) and all \(\alpha,\beta\) in the low-imbalance range,
\[
1-\bigl\langle\widehat{\cG}^{S}_{\alpha,\beta}\big|\widehat{\cG}^{S;LR}_{\alpha,\beta}\bigr\rangle^2\le C_1k^2t^{bk}.
\]
In particular \(\hatket{\cG^{S;LR}_{\alpha,\beta}}\) uniformly superpolynomially approximates \(\hatket{\cG^{S}_{\alpha,\beta}}\) in the sense of \cite[Definition~5.1]{wl}.
\end{proposition}

\begin{proof}
Put \(x_h:=\cN(\cG^{S;L,h}_{\alpha,\beta})\), \(\rho':=|S|^2t^{|R|-q}\) and \(\rho'':=|S|^2t^{|L|-p}\). Since \(|R|-q\ge(f_R-a_R)k-O(1)\), \(|L|-p\ge(f_L-a_L)k-O(1)\), and \(f_R-a_R\) and \(f_L-a_L\) exceed \(b\), both \(\rho'\) and \(\rho''\) are at most \(\frac14\) and at most \(C_1k^2t^{bk}/8\) for large \(k\), with \(C_1:=8(f_L+f_R+1)^2\). Lemmas~\ref{lem:image} and~\ref{lem:phi} give \(x_{h+1}\le\rho'(x_h+x_{h+1})\), hence \(x_{h+1}\le2\rho' x_h\) for \(0\le h<q\), and
\[
\cN(\cG^{S;L}_{\alpha,\beta})=\sum_{h=1}^{q}x_h\le\sum_{h\ge1}(2\rho')^hx_0\le4\rho'\,\cN(\cG^{S;LR}_{\alpha,\beta}).
\]
This replaces \cite[(5.17)--(5.18)]{wl}. The reflected construction, which reverses the walk and exchanges up- and down-steps, gives \(\cN(\cG^{S;R}_{\alpha,\beta})\le4\rho''\,\cN(\cG^{S;LR}_{\alpha,\beta})\). The identity \cite[(5.11)]{wl}, \(1-\langle\widehat{\cG}^S|\widehat{\cG}^{S;LR}\rangle^2=(\cN(\cG^{S;L})+\cN(\cG^{S;R}))/\cN(\cG^S)\), finishes the proof.
\end{proof}

\subsection{Short interfaces}

\begin{lemma}[replaces the map \(\Psi_r\) of {\cite[\S5.3, p.~29]{wl}}]\label{lem:psi}
For \(r\ge2\) there is a map \(\Psi_r:\cG^{S;LR,r}_{\alpha,\beta}\to\cG^{S;LR,r-2}_{\alpha,\beta}\) with \(\cA(\Psi_r(w))\le\cA(w)-(4r-6)\) and at most \(s|S|^2\) preimages for every image.
\end{lemma}

\begin{proof}
Let \(w=w_Lw_R\) have cut height \(r\), with \(w_L\in\cG^L_{\alpha,\eta}\), \(\eta=(c_1,\dots,c_r)\). For \(1\le i\le r\) let \(x_i\) be the unmatched up-step of \(w_L\) from height \(i-1\) to \(i\), and \(y_i\) the unmatched down-step of \(w_R\) from height \(i\) to \(i-1\). By \cite[Proposition~5.7]{wl} applied to \(w_L\), the walk stays at height \(\ge i\) between \(x_i\) and the cut; it stays there before \(y_i\) on \(R\) as well, since \(y_i\) is the first descent of \(w_R\) below \(i\). So \(x_i\) and \(y_i\) are matched in \(w\), both of colour \(c_i\). Define \(\Psi_r(w)\) by replacing \(x_2\) by \(\dn^{c_1}\) and \(y_2\) by \(\up^{c_1}\).

Let \(i\le\varkappa<j\) be the positions of \(x_2\) and \(y_2\). The vertices \(i,\dots,j-1\) are lowered by \(2\) and all others are unchanged. These vertices have height \(\ge2\) in \(w\), so the new heights are non-negative, and the global minimum \(0\) is still attained on \(L\) (before \(x_1\)) and on \(R\) (after \(y_1\)). From vertex \(i\) (height \(2\)) to the cut (height \(r\)) there are at least \(r-2\) steps, and from the cut to vertex \(j-1\) (height \(2\)) another \(r-2\); hence \(j-i\ge2r-3\), and the area drops by \(2(j-i)\ge4r-6\). The new down-step at \(i\) runs from \(1\) to \(0\) and is the first return to height \(0\) after \(x_1\), so it is matched to \(x_1\), with colour \(c_1\). The new up-step at \(j\) runs from \(0\) to \(1\), and the walk stays at height \(\ge1\) until \(y_1\), so it is matched to \(y_1\), with colour \(c_1\). The matched pairs inside \(w_L\) or inside \(w_R\) do not enclose \(x_2\) or \(y_2\), which are unmatched there, so they persist with their colours. The steps \(x_3,\dots,x_r\) and \(y_3,\dots,y_r\) become the crossing steps. Hence \(\Psi_r(w)\in\cG^L_{\alpha,(c_3,\dots,c_r)}\times\cG^R_{(c_r,\dots,c_3),\beta}\subseteq\cG^{S;LR,r-2}_{\alpha,\beta}\). The image, the positions \(i,j\) and the erased colour \(c_2\) determine \(w\).
\end{proof}

\begin{proposition}[{\cite[Lemma~5.4, p.~22]{wl}} for the Fredkin chain]\label{prop:low}
Let \(\cG^{S,<bk}_{\alpha,\beta}:=\bigcup_{r<bk}\cG^{S;LR,r}_{\alpha,\beta}\). Then \(\hatket{\cG^{S,<bk}_{\alpha,\beta}}\) uniformly superpolynomially approximates \(\hatket{\cG^{S}_{\alpha,\beta}}\) over the low-imbalance range.
\end{proposition}

\begin{proof}
Put \(W_r:=\cN(\cG^{S;LR,r}_{\alpha,\beta})\). Lemmas~\ref{lem:image} and~\ref{lem:psi} give \(W_r\le s|S|^2t^{4r-6}W_{r-2}\) for \(r\ge2\). Summing over \(r\ge bk\),
\[
1-\bigl\langle\widehat{\cG}^{S;LR}_{\alpha,\beta}\big|\widehat{\cG}^{S,<bk}_{\alpha,\beta}\bigr\rangle^2=\frac{\sum_{r\ge bk}W_r}{\sum_rW_r}\le s|S|^2t^{4bk-6},
\]
which replaces \cite[(5.22)--(5.23)]{wl}, where \(t^{4bk-2}\) appears. Together with Proposition~\ref{prop:first}, the transitivity lemma \cite[Lemma~B.2, p.~84]{alm}, used in the same way in \cite[p.~30]{wl}, gives the claim. For \(r<bk\) all the sectors involved are admissible, by the margins of \cite[Assumption~5.2]{wl}.
\end{proof}

\subsection{High imbalance}
Fix \(0<c<\min\{f_L,f_R\}\) as in \cite[\S6]{wl}, and consider \(\alpha,\beta\) with \(|\alpha|+|\beta|\le|S|\) and \(q=|\beta|>|R|+ck\). For \(\beta=\beta^-\beta^R\) with \(|\beta^R|=|R|\), the right product state of \cite[(6.1), p.~31]{wl} is \(\ket{PGS^{S;(R)}_{\alpha,\beta}}:=\hatket{\cG^L_{\alpha,\beta^-}}\otimes\ket{\up^{\beta^R}}\). For \(m\ge0\) let \(\cG^{S;(m)}_{\alpha,\beta}\) be the set of walks of \(\cG^S_{\alpha,\beta}\) with exactly \(m\) down-steps in \(R\). We layer by \(m\) instead of by the number of balanced steps in \(R\), which is the layering of \cite[\S6.1]{wl}.

\begin{lemma}[replaces the map \(\Theta_z\) of {\cite[\S6.2, p.~33]{wl}}]\label{lem:theta}
Assume \(q\ge|R|+2\). Then:
\begin{enumerate}
\item[(i)] every down-step in \(R\) is matched, and \(\cG^{S;(0)}_{\alpha,\beta}=\cG^L_{\alpha,\beta^-}\times\{\up^{\beta^R}\}\);
\item[(ii)] for every \(m\ge0\) there is a map \(\Theta_m:\cG^{S;(m+1)}_{\alpha,\beta}\to\cG^{S;(m)}_{\alpha,\beta}\) with \(\cA(\Theta_m(w))\le\cA(w)-2(q-|R|-1)\) and at most \(s|S|^2\) preimages for every image.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The steps \(s_1,\dots,s_q\) are distinct and \(q>|R|\), so \(s_1\in L\); all unmatched down-steps precede \(s_1\), and every step of \(R\) is therefore balanced or an unmatched up-step. A balanced up-step in \(R\) has its partner, a down-step, in \(R\). So a walk with no down-step in \(R\) has \(R\) filled by unmatched up-steps, coloured by the last \(|R|\) letters of \(\beta\); the converse holds by concatenation, as in \cite[Proposition~6.2, p.~32]{wl}.

(ii) Let \(w\in\cG^{S;(m+1)}_{\alpha,\beta}\). Let \(b_1\) be the last down-step of \(R\), at position \(j\), running from \(g+1\) to \(g\). The steps after it are up-steps, hence unmatched, namely \(s_{g+1},\dots,s_q\), and since there are at most \(|R|-1\) of them, \(g\ge q-|R|+1\ge3\). The partner \(b_2\) of \(b_1\), of colour \(c\), runs from \(g\) to \(g+1\) and lies after \(s_g\), because the pair \((b_2,b_1)\) cannot enclose \(s_g\). The step \(s_2\) has position \(i\le|S|-q+2\le|L|\). Define \(\Theta_m(w)\) by replacing \(s_2\) by \(\dn^{\beta_1}\) and \(b_1\) by an up-step, and then recolouring the unmatched up-steps by \(\beta\).

The vertices \(i,\dots,j-1\) are lowered by \(2\) and the others are unchanged. These vertices have height \(\ge2\) in \(w\) (\cite[Proposition~5.7]{wl}), and the global minimum \(0\), attained before \(s_1\), and the starting height \(p\) are unchanged. The area drops by \(2(j-i)\ge2(|L|+1-(|S|-q+2))=2(q-|R|-1)\). The new down-step at \(i\) runs from \(1\) to \(0\) and is matched to \(s_1\), whose colour is \(\beta_1\). The step \(b_2\) now runs from \(g-2\) to \(g-1\), and the walk after it never returns to \(g-2\), so it is unmatched; the new up-step at \(j\), from \(g-1\) to \(g\), is followed only by up-steps and is unmatched; and \(s_3,\dots,s_g\) remain unmatched. Every other matched pair lies entirely inside or entirely outside the stretch between \(i\) and \(j\) and persists with its colour. The unmatched up-steps of the image are \(s_3,\dots,s_g,b_2\), the new up-step and \(s_{g+1},\dots,s_q\), which are \(q\) in total; the unmatched down-steps are unchanged. After recolouring, \(\Theta_m(w)\in\cG^S_{\alpha,\beta}\). It has exactly \(m\) down-steps in \(R\), since \(b_1\) became an up-step and \(s_2\in L\). The image, the positions \(i,j\) and the colour \(c\) determine \(w\).
\end{proof}

\begin{proposition}[{\cite[Lemma~6.1, p.~31]{wl}} for the Fredkin chain]\label{prop:high}
With \(\rho_k:=s|S|^2t^{2ck-2}\) and for \(k\) so large that \(\rho_k<1\) and \(ck\ge2\),
\[
1-\bigl\langle\widehat{\cG}^S_{\alpha,\beta}\big|PGS^{S;(R)}_{\alpha,\beta}\bigr\rangle^2\le\frac{\rho_k}{1-\rho_k}
\qquad\text{whenever }|\alpha|+|\beta|\le|S|,\ |\beta|>|R|+ck .
\]
The same holds for \(|\alpha|>|L|+ck\) and the left product state of \cite[(6.2)]{wl}.
\end{proposition}

\begin{proof}
Put \(W'_m:=\cN(\cG^{S;(m)}_{\alpha,\beta})\). Lemmas~\ref{lem:image} and~\ref{lem:theta} give \(W'_{m+1}\le s|S|^2t^{2(q-|R|-1)}W'_m\le\rho_kW'_m\), hence \(\sum_{m\ge1}W'_m\le\frac{\rho_k}{1-\rho_k}W'_0\). By Lemma~\ref{lem:theta}(i), \(\cG^{S;(0)}_{\alpha,\beta}\) is the support of the product state, and the identity \cite[(6.8)]{wl} with \(W'\) in place of \(W\) gives the bound. This replaces \cite[(6.12)--(6.13)]{wl}. The second statement follows by reflection.
\end{proof}

\section{Assembly}\label{sec:assembly}

\subsection{The parts of the Motzkin argument that carry over}\label{sec:transfer}
After the sector reduction (Proposition~\ref{prop:sectors}), Wang and Lemm prove that the overlap \(\|\Pi_{[k+1,3k]}E_k\|\) tends to \(0\), in \cite[\S\S7 and~9 and Appendices~A--C]{wl}. The statements involved are: Proposition~3.6 (p.~17), proved in \S9 (pp.~58--61); Theorem~4.1 (p.~17); Propositions~7.1--7.3 and Lemma~7.4 (p.~35); Lemma~7.5 (p.~38), proved in Appendix~B (pp.~64--67); Lemma~7.6 (p.~40), proved in Appendix~C (pp.~67--73); Lemma~7.8 (p.~44); and Lemmas~A.1--A.3 (pp.~61--63). We checked that their proofs use only the following properties of the model:
\begin{enumerate}
\item[(P1)] the open-chain ground spaces and their sector structure: Lemma~\ref{lem:ground} and Proposition~\ref{prop:sectors};
\item[(P2)] the approximation statements \cite[Lemmas~5.4 and~6.1]{wl}, which hold for the Fredkin chain by Propositions~\ref{prop:low}, \ref{prop:first} and~\ref{prop:high}, together with properties of the supports of the approximating states: where their walks attain height \(0\), interface heights \(r<bk\), and the forced blocks \(\up^{\beta^R}\), \(\dn^{\alpha^L}\); these properties are the same for Dyck walks;
\item[(P3)] \(|h_i-h_{i-1}|\le1\) for consecutive vertices, for instance in the height comparisons of Appendix~B and in the forced blocks and overlap count of Appendix~C and \S9; in Appendix~C, an initial run of down-steps consists of unmatched down-steps, which holds for Dyck walks;
\item[(P4)] the relative rank-one estimate \cite[Lemma~7.7, p.~41]{wl}, which we replace in \S\ref{sec:parity}.
\end{enumerate}
In \cite{wl}, flat steps enter only through Lemma~2.2, the proof of Lemma~3.4, Lemma~5.9, the maps \(\Psi_r\) and \(\Theta_z\), and the recursion of \S8.1. Each of these has been replaced above, by Lemma~\ref{lem:ground}, Proposition~\ref{prop:sectors}(b), Lemmas~\ref{lem:phi}, \ref{lem:psi} and~\ref{lem:theta}, and Lemma~\ref{lem:recursion}. The arguments of \cite{wl} are written for an integer block length \(k\in\N\) and hold in particular along even \(k\), with convention~(C2) for empty sectors.

\subsection{The parity edit and the rank-one estimate for the middle block}\label{sec:parity}
In \cite[\S\S7.3--7.4]{wl} the interval \([1,3k]\) is split into blocks \(A,B,C\), and a global sector \((\alpha,\beta)\) on \([1,3k]\) with \(p=|\alpha|\), \(q=|\beta|\) is expanded over the interface lengths \(r\) at \(A|B\) and \(v\) at \(B|C\), with \(0\le r,v<bk\). For Dyck walks \(M^A_{p,r}\ne0\) forces \(r\equiv|A|-p\), and \(M^C_{v,q}\ne0\) forces \(v\equiv|C|-q\pmod2\). Since \(p+q\equiv3k=|A|+|B|+|C|\), every pair \((r,v)\) that contributes satisfies
\[
r+v\equiv|B|\pmod2 .
\]
After the vanishing terms are removed, the sums over \(r,v\) in \cite[(7.26)--(7.41)]{wl} and in Lemma~7.8 run over \(r\equiv|A|-p\) and \(v\equiv|C|-q\) only. On these index sets the weights \(u_r,w_v\) of Lemma~7.8 are positive, and the proofs of \cite[\S7.4]{wl} and Lemma~7.8 apply unchanged. The rank-one estimate is used only for pairs with \(r+v\equiv|B|\), where it is supplied by Theorem~\ref{thm:rank-one}:

\begin{lemma}[{\cite[Lemma~7.7, p.~41]{wl}} for the Fredkin chain]\label{lem:middle}
With \(B\), \(b\), \(c\) as in \cite[\S7.3]{wl}, there is a sequence \(\delta_k\to0\), exponentially fast, such that for all sufficiently large \(k\) there are positive \(a^B_{k,r}\), \(b^B_{k,v}\) \((0\le r,v<bk)\) with
\[
M^B_{r,v}=a^B_{k,r}b^B_{k,v}(1+\Delta_{r,v}),\qquad\sup\bigl\{|\Delta_{r,v}|:\ 0\le r,v<bk,\ r+v\equiv|B|\ (\mathrm{mod}\ 2)\bigr\}\le\delta_k .
\]
\end{lemma}

\begin{proof}
Apply Theorem~\ref{thm:rank-one} with \(\ell=|B|\). By the choice of parameters in \cite[\S7.1 and Lemma~7.7]{wl}, \(|B|-r-v\ge\frac{1-4c-2b}{2}k\) for \(r,v<bk\), which exceeds \(L_0\) for large \(k\); so \(\delta_k:=C\vartheta^{(1-4c-2b)k/2}\) works, as in \cite[\S8.6, p.~58]{wl}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
By \S\S\ref{sec:transfer}--\ref{sec:parity}, the conclusions of \cite[Propositions~7.1--7.3]{wl} hold for the Fredkin chain, and with them the analogue of \cite[Theorem~4.1]{wl}:
\[
\lim_{k\to\infty,\ k\ \mathrm{even}}\ \sup_{\alpha,\beta}\ \sup_{\phi}\ \langle\phi|\Pi_{[k+1,3k]}|\phi\rangle=0,
\]
where \(\phi\) runs over the unit vectors of \(\cH^{[1,3k]}_{\alpha,\beta}\cap\operatorname{range}E_k\). The analogue of \cite[Proposition~3.6]{wl} gives \(\|\Pi_{[k+1,3k]}E_kP_{\mathrm{imp}}\|\to0\). By Proposition~\ref{prop:sectors}(c), \(\|\Pi_{[k+1,3k]}E_k\|\to0\) along even \(k\). Frustration freeness gives \(\Pi_{[k+1,3k]}\Pi_{[1,3k]}=\Pi_{[1,3k]}\), hence \(\Pi_{[k+1,3k]}\Pi_{[1,2k]}-\Pi_{[1,3k]}=\Pi_{[k+1,3k]}E_k\) \cite[p.~13]{wl}. Choose an even \(k_0=k_0(s,t)\) with \(\|\Pi_{[k_0+1,3k_0]}E_{k_0}\|<\frac12\). Corollary~\ref{cor:criterion} gives a uniform open-chain gap \(\gamma_0>0\), and Lemma~\ref{lem:reduction} gives the theorem with \(c(s,t)=\gamma(\gamma_0,t)\). \qed

\section{Remarks}

\begin{remark}[checks]\label{rem:checks}
The ancillary script \texttt{pei-2026-fredkin-gap-check.py} (Python standard library, about one second) performs four groups of checks; they are not used in the proofs. (A) In every sector of chains of \(8\) sites (\(s=1\)), \(7\) sites (\(s=2\)) and \(6\) sites (\(s=3\)), the states \(\ket{\cG_{\alpha,\beta}}\) satisfy all zero-energy relations of Lemma~\ref{lem:ground}, and the ratio in Lemma~\ref{lem:boundary} is at least \(1-t^2\), in exact rational arithmetic. (B) The recursion of Lemma~\ref{lem:recursion} agrees exactly with enumeration of all walks of lengths \(11\) and \(12\). (C) For \((t,s)=(0.3,3),(0.8,2),(0.95,1)\): \(-\lambda_\ell\) is an eigenvalue of \(T^{(\ell)}\); \(\rho_\ell=0.087\), \(0.557\), \(0.818\) for \(\ell=40\), and essentially the same for \(\ell=10\) and \(20\); \(\max_qc_q/t^{2q}=1\), attained at \(q=0\); and the relative error of Theorem~\ref{thm:rank-one} decays geometrically in \(\ell-p-q\) (Remark~\ref{rem:wl8}). (D) The maps of Lemmas~\ref{lem:phi}, \ref{lem:psi} and~\ref{lem:theta} were applied to every properly coloured walk, every sector and every split \(S=LR\) of chains with \((|S|,s)=(10,2),(9,3),(12,1)\), and their image sectors, classes, area drops and the reconstruction of preimages were verified. For \((10,2)\) there are \(16316\), \(8388\) and \(1500\) applications, and \(2928\) of the \(16316\) images of \(\Phi_h\) stay in the class \(h+1\).
\end{remark}

\begin{remark}[scope]
The proof gives no explicit value of \(c(s,t)\): Lemma~\ref{lem:perron} rests on compactness, and the block length \(k_0\) comes from limits. We have not considered the inhomogeneous deformations of \cite{zk} with site-dependent parameters, nor \(t_A\ne t_B\) in a translation-invariant form.
\end{remark}

\section*{Acknowledgements}
The overall strategy and most of the supporting estimates are those of Wang and Lemm \cite{wl} and of Andrei, Lemm and Movassagh \cite{alm}, credited at each step above.

\end{document}